\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Rset}{\mathcal R}
\newcommand{\Torus}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\sgn}{sgn}
\title{Polynomial decay of the length-averaged critical bridge mass
on the cubic lattice}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $b_j$ count self-avoiding bridges of length $j$ from the origin of
the cubic lattice and let $\mu$ be the connective constant. We prove that
the average of $b_j\mu^{-j}$ over $1\le j\le N$ is $O(N^{-\kappa})$ with $\kappa=10^{-6}$.
Equivalently, if $L$ is the length of a critical irreducible bridge,
then $\E\min(L,N)\ge cN^\kappa$ for some $c>0$.
The proof proceeds by contradiction. If this capped mean is at most
$N^\kappa$ along an unbounded sequence, conditioning on $L\le N$ gives
a law of mean at most $2N^\kappa$ at little cost in critical mass.
Using independent samples from this law, we join two vertical bridges
by a horizontal bridge and two short turns.
A Fourier estimate controls intersections using the common transverse
coordinate. To bound the multiplicity of the join, we use horizontal
displacements on nested intervals to assign weights to possible junction
times. A renewal estimate yields a polynomial gain at the true junction.
This gain contradicts the upper bound obtained
by summing over all possible decompositions of each output bridge.
\end{abstract}



\section{Introduction}
A walk $\gamma$ is an injective nearest-neighbour path from zero in
$\Z^3$. Let $c_j$ count walks of length $j$ (number of edges), and put
\[
 \mu=\inf_{j\ge1}c_j^{1/j},\qquad w(\gamma)=\mu^{-|\gamma|}.
\]
Mass means the sum of these weights. Write $y,x,z$ for the coordinates,
with subscripts for times. A bridge of length $j>0$ satisfies
$0<y_i\le y_j$ for $1\le i\le j$. Let $b_j$ count these bridges.
An irreducible bridge, or \emph{atom}, has no internal cut into two
bridges. Pieces are translated to start at zero and concatenated by
matching endpoints. Interchanging $x,y$ defines $x$-bridges and $x$-atoms.

\begin{theorem}\label{main}
The atom weights sum to one. Let $L$ be the length under this law.
For $\kappa=10^{-6}$ there exist $c>0$ and $C<\infty$ such that for
every integer $N\ge1$,
\begin{equation}\label{result}
 \frac1N\sum_{j=1}^N b_j\mu^{-j}\le C N^{-\kappa},
 \qquad M_N:=\E\min(L,N)\ge cN^\kappa .
\end{equation}
The two bounds are equivalent up to the constants.
\end{theorem}

Kesten's normalization identifies $b_j\mu^{-j}$ as a renewal
probability. Duminil-Copin and Hammond \cite[Lemma~2.2 and
Theorem~2.5]{DCH} recall the normalization and prove $\E L=\infty$.
Consequently the average in \eqref{result} tends to zero.
Arik\"ok, Panagiotis, Pischke and Powell \cite[Theorems~1.4--1.5]{APPP}
obtain an $O(1/\log\log N)$ bound and a lower bound on
$\E[L\mathbf1_{\{L\le N\}}]$. Our $M_N$ also includes $N\Prob(L>N)$.
Shmalo \cite[Corollary~2 and question~2 on p.~10]{Shmalo} obtains $O(1/\log N)$ and
asks for polynomial decay in dimensions three and four.
Theorem~\ref{main} answers the three-dimensional case.
On the hexagonal lattice Krachun and Panagiotis \cite{KP} prove
polynomial decay of the critical bridge mass at fixed height.
The length average here leaves open a pointwise power bound for
$b_N\mu^{-N}$.

Our join adapts the turns and five-piece construction of
\cite[Lemma~6 and proof of Proposition~5]{Shmalo}.
The main counting difficulty is to locate the end of the first
vertical arm. A test interval just beyond this junction sees positive
horizontal displacement if it straddles a renewal of the horizontal
arm. Just before the junction the sign is symmetric by reflection.
We use this difference at logarithmically many scales. The cost of
missed renewals is controlled by the logarithm of a single mean length.

\section{Critical renewal law}
A bridge splits at an internal time $k$ precisely when
\begin{equation}\label{split}
 \max_{0\le i\le k}y_i=y_k<\min_{k<i\le j}y_i .
\end{equation}
Cutting at all splits gives bridges. Any further split in a piece
would extend globally since earlier heights are at most its initial
height and later ones exceed its final height. Conversely, each atom
of a concatenation lies strictly above its predecessors after leaving
its start. Every junction is a split and any additional split would
restrict to one inside an atom. Thus bridges correspond bijectively
to nonempty finite atom lists.

\begin{lemma}[Kesten's normalization]\label{normal}
The total mass of atoms is one.
\end{lemma}
\begin{proof}
Positive coordinate steps and unrestricted steps give $3\le\mu\le6$.
Cutting walks gives $c_{a+b}\le c_ac_b$, with $c_0=1$.
For $0<u<1/\mu$ choose $k$ with $c_ku^k<1$. Summing by residue modulo
$k$ gives $\sum c_ju^j<\infty$ by geometric series. If $F(u)$ sums
$u^{|\gamma|}$ over atoms, then $\sum_{j\ge1}b_ju^j=\sum_{s\ge1}F(u)^s$,
so $F(u)<1$. Monotone convergence gives $F(1/\mu)\le1$.

Strict inequality would give finite total bridge mass $\sum_{a\ge1}B_a$,
grouped by final height $a$. Call a walk positive if it stays strictly
above zero after its start, allowing the empty walk. Cut a nonempty positive walk
at its last maximum, then the last minimum of the suffix, alternating
until done. Each piece stays strictly to one side of its initial level
after departure, by positivity or the last occurrence rule. All vertices
after the cut lie strictly between the two endpoint levels of the piece
just removed. Thus spans strictly decrease. Reflecting descending pieces
in their initial levels gives bridges from which alternate reflections
recover the walk. Positive walk mass is at most
$\prod_a(1+B_a)\le\exp(\sum_a B_a)<\infty$.

Split any walk at its first minimum. Reverse the prefix and prepend a
$+y$ step from below the minimum to the suffix. Both paths are positive
after translation and determine the walk. Their product weight is the
original divided by $\mu$, forcing finite walk mass despite
$c_j\mu^{-j}\ge1$ for every $j$.
\end{proof}

For independent copies $L_i$ of $L$, let $S_i=\sum_{k=1}^i L_k$,
$S_0=0$. The list bijection gives
\begin{equation}\label{renew}
 u_0=1,\qquad u_j:=\Prob(\exists i:S_i=j)=b_j\mu^{-j}\le1\quad(j>0).
\end{equation}

\begin{lemma}\label{cap}
For any positive integer length law, with $M_N,u_j$ defined as above,
\[
 N\le M_N\sum_{j=0}^{N-1}u_j\le2N .
\]
\end{lemma}
\begin{proof}
Sum $\min(L_{i+1},N)$ over starts $S_i<N$. Before the last start
all lengths count in full. The last term lies between the remaining
distance to $N$ and $N$. Taking expectations gives the claim since
each start is independent of its next length.
\end{proof}

Since $u_N\le u_0$, the mean bound in \eqref{result} gives the average
bound with $C=2/c$. Conversely the average bound gives
$\sum_{j<N}u_j\le1+CN^{1-\kappa}$ and hence $c=1/(1+C)$.

\section{Joining three arms}
Throughout the proof $a_i$ denote positive constants independent of $N$.
Suppose for a contradiction that $M_N\le N^\kappa$ along unbounded
integers $N$. All asymptotics are along this sequence. Write
$\rho=\Prob(L\le N)$ and use a star for conditioning on $L\le N$.
Then
\[
 1-\rho\le N^{\kappa-1},\qquad 1\le m:=\E_*L\le M_N/\rho\le2N^\kappa
\]
eventually. Set
\[
\begin{aligned}
 n&=\lfloor N^{1/2}\rfloor,& h&=\lceil N^{1/2+2\kappa}\rceil,&
 D&=\lceil N^{1/2+4\kappa}\rceil,\\
 W&=\lceil N^{6\kappa}\rceil,& t&=\lceil N^{8\kappa}\rceil,&
 P&=\lceil400tm\rceil+2 .
\end{aligned}
\]
Eventually $P\le N^{10\kappa}$ and $\rho^{4h+2n+100t}=1-o(1)$ since
$(4h+2n+100t)(1-\rho)=o(1)$.

Under a law $\Pi$, sample five independent paths $\tau=(A,U,B,V,C)$.
The arms $A,B,C$ consist of independent starred atoms along $+y,+x,+y$,
respectively, with counts $a,b,d$ uniform on the respective integer
intervals $[h,2h],[n,2n],[h,2h]$. Sample the turns $U,V$ proportionally
to weight from families of masses $Z_U,Z_V$ specified below.
Concatenate the increments in tuple order to form $\omega$, allowing
collisions. Write $\Delta_y$ for final minus initial height. Put
\[
 T=|A|,\qquad E=\{\Delta_y B\ge2P\}.
\]
Let $G$ be the event that $E$ holds and the lengths and placed vertex
sets satisfy
\begin{equation}\label{good}
 \begin{gathered}
 |\omega|\le D,\qquad |U|+|B|+|V|<h,\\
 A\cap B=B\cap C=\varnothing .
 \end{gathered}
\end{equation}

\begin{proposition}[Successful joins]\label{join}
There are turn families of lengths in $[1,P]$ and masses
$Z_U,Z_V\ge a_1P^{-4}$ such that
$\Pi(E)=1/2+o(1)$ and $\Pi(E\setminus G)=o(1)$.
On $G$ the output $\omega$ is a bridge.
\end{proposition}

\begin{proposition}[Junction scores]\label{score}
Under the law of Proposition~\ref{join}, one can choose an independent
random shift $\sigma$ and positive scores $Q_\omega(l)$ depending only
on $\omega,N,\sigma,l$ such that
\begin{align}
 \sum_{l=0}^D Q_\omega(l)&\le D+1+2N^{1/8}
     &&\text{for every output and shift},\label{total}\\
 \E_{\Pi,\sigma}[\log Q_\omega(T)\mid G]&\ge(\log N)/4000
     &&\text{for all large $N$}.\label{gain}
\end{align}
\end{proposition}

We prove Proposition~\ref{score} first, using only the turn length
bound and the two probability estimates of Proposition~\ref{join}.
Section~\ref{count} combines the two propositions by counting
decompositions with weight $Q_\omega(T)$. All logarithms are natural.

\section{Locating the first turn}
\begin{proof}[Proof of Proposition~\ref{score}]
Let $\Rset$ consist of the powers of eight in $[N^{1/16},N^{1/8}]$.
Then $|\Rset|=(\log N)/(16\log 8)+O(1)$ and eventually each scale
is divisible by eight. Take $\sigma$ uniform on $\{0,\ldots,R-1\}$
independently of the tuple, where $R=\max\Rset$. At scale $r\in\Rset$
partition integer times into intervals $I=[s,s+r)\cap\Z$ with
$s\in\sigma+r\Z$. For each $I$ put
\[
 i=s+r/4,\qquad j=s+3r/4,\qquad S_I=\sgn(x_j-x_i),
\]
using the coordinates of $\omega$, with sign zero for ties or missing
vertices. For $l\in I$ set
\[
 F_r(l)=
 \begin{cases}
  1+S_I/4 & 0\le l-s<r/8,\\
  1-S_I/4 & 7r/8\le l-s<r,\\
  1 & \text{otherwise},
 \end{cases}
 \qquad Q_\omega(l)=\prod_{r\in\Rset}F_r(l).
\]
Thus every decomposition of the same output uses the same scores.

The eight factors on the eighths sum to eight. Since the partitions
have a common shift, induction gives
\[
 \sum_{l\in I}\prod_{\substack{r'\in\Rset\\r'\le r}}F_{r'}(l)=r .
\]
At the finest scale the eighths have equal size. At every larger
scale each eighth is a child interval contributing its length times
its parent factor. Whole $R$-intervals meeting $[0,D]$ contain at most
$D+1+2R$ integers, allowing an overhang at each end. Positivity gives
\eqref{total}.

Fix $r$ and use the interval containing $T$. Conditional on any tuple,
$\delta=T-s$ is uniform on $\{0,\ldots,r-1\}$ since $r\mid R$.
Thus the events $F=\{\delta<r/8\}$ and $J=\{\delta\ge7r/8\}$ each
have probability $1/8$ and are independent of the tuple. Write
$X_r=\log F_r(T)$, which vanishes off $F\cup J$. Expectations below
include the shift.

\paragraph{First eighth.}
On $F$, relative to the start of $B$ the test times satisfy
\begin{align*}
 0&<i-T-|U|=r/4-\delta-|U|\le r/4,\\
 r/2&<j-T-|U|=3r/4-\delta-|U|<|B|,
\end{align*}
since $P=o(N^{1/16})$ and $|B|\ge n>R$ eventually.
An atom boundary in $[r/4,r/2)$ from the start of $B$ forces $S_I=1$
by \eqref{split} along $x$, even if the earlier test is at the boundary.

Let $p_r$ be the unconditional probability of no such boundary.
Extend the starred list independently to infinity, leaving this window
unchanged. Put $H(s)=\E_*\min(L,s)$. On a miss, the last renewal
strictly before $r/4$ starts a length greater than $r/4$ since the next
renewal is at least $r/2$. Counting all starts before $r/4$ by
Lemma~\ref{cap} and using independence of each next length gives
\begin{align*}
 p_r&\le\frac{r/2}{H(r/4)}\Prob_*(L>r/4)\\
 &\le4\frac{H(r/4)-H(r/8)}{H(r/4)}
 \le4\log\frac{H(r/4)}{H(r/8)} .
\end{align*}
Indeed the caps differ by $r/8$ on that tail and $1-1/x\le\log x$
for $x\ge1$. The intervals $[r/8,r/4]$ are disjoint across scales.
By monotonicity and $1\le H\le m$ there, $\sum_r p_r\le4\log m$.

By independence of $F$ from the tuple, the miss probability given
$G\cap F$ is at most $p_r/\Pi(G)\le3p_r$ eventually. A hit gives a factor
$5/4$ and the worst factor is $3/4$, so
\[
 \E[X_r\mid G\cap F]\ge\log(5/4)-3p_r\log(5/3).
\]

\paragraph{Last eighth.}
On $J$ we have $0<i<j<T$ since $T\ge h>R$. Reflect $A$ alone by
negating its $x$-increments. This preserves the joint law, $T$, the
shift, $J$ and $E$, and negates $S_I$. Pairing opposite signs and
allowing ties of log factor zero gives
\[
 \E[X_r\mid E\cap J]\ge\tfrac12\log(15/16).
\]
Reflection may change $G$. However, the fraction discarded from
$E\cap J$ to obtain $G\cap J$ is exactly
$\epsilon_N=\Pi(E\setminus G)/\Pi(E)=o(1)$ by independence of $J$
from the tuple. Writing the former mean as a mixture and bounding the
difference of component means by the range of $X_r$ gives, uniformly,
\[
 \E[X_r\mid G\cap J]\ge\tfrac12\log(15/16)-\epsilon_N\log(5/3).
\]

\paragraph{Accumulated gain.}
Linearity, without independence between scales, now gives
\begin{align*}
 \E[\log Q_\omega(T)\mid G]
 &\ge\frac{|\Rset|}{8}
 \big(\log(5/4)+\tfrac12\log(15/16)-o(1)\big)\\
 &\quad-\frac{12}{8}\log(5/3)\log m .
\end{align*}
Integrating $1/x$ gives $\log(5/4)\ge1/5$, $\log(15/16)\ge-1/15$
and $\log(5/3)\le2/3$. Also $\log 8<9/4$ since
$1+3/4+(3/4)^2/2>2$. Using $\log m\le\kappa\log N+\log 2$, we obtain
\begin{align*}
 \frac{\E[\log Q_\omega(T)\mid G]}{\log N}
 &\ge\frac{1/5-1/30}{8\cdot16\cdot(9/4)}-\kappa-o(1)\\
 &=1/1728-\kappa-o(1)>1/4000
\end{align*}
for all sufficiently large $N$.
\end{proof}

\section{Intersections of perpendicular arms}
Read an arm forward from its start or backward from its end, translating
the reading origin to a prescribed site.

\begin{lemma}\label{perp}
Take independent starred arms along $y,x$ with fixed atom counts between
$1$ and $N$. For reading origins at graph distance at least $50t$,
the meeting probability is $O(N^{-\kappa}(\log N)^2)=o(1)$ uniformly
in origins, counts and readings.
\end{lemma}
\begin{proof}
Backward reading reverses the atom list and traverses each atom from
end to start. Either way, pieces within an arm are independent with a
common law, axial displacements have fixed strict sign and transverse
reflections preserve the law. Extend the lists independently to infinity.
A meeting within the first $W$ pieces of both arms needs combined length
at least $50t$, of probability at most $2Wm/(50t)=O(N^{-\kappa})$.

Number pieces from zero and give every vertex of piece $j$ weight $q^j$,
$q=1-1/N$, including both endpoints. Count coincident pairs of vertices
with product weight, restricting one arm to indices $j\ge W$ and leaving
the other unrestricted. Sum over both choices of restricted arm. Every
remaining meeting in the original lists contributes at least $q^{2N}$,
bounded away from zero.

Use normalized Lebesgue measure $\nu$ on $\Torus=[-\pi,\pi]$ with ends
identified and on its products. For a piece $\eta$ of the restricted arm
with relative vertices $\eta_l$ and displacement $X$, put
\[
 f(\xi)=\E e^{\ii\xi\cdot X},\qquad
 J(\xi)=\E\sum_{l=0}^{|\eta|}e^{\ii\xi\cdot\eta_l},
 \qquad \xi\in\Torus^3 .
\]
From origin $v$ the expected weighted sum of vertex phases is
\[
 e^{\ii\xi\cdot v}J(\xi)\frac{(qf(\xi))^W}{1-qf(\xi)}
\]
since piece $j$ follows $j$ independent displacements. The other arm
uses its own data, characteristic function $g$ and lower index zero.
Integrating the first random phase sum times the conjugate of the second
counts coincident pairs by orthogonality. Independence and finite
expected total weights $\le(m+1)/(1-q)$ justify termwise expectation
and integration. Since each $|J|\le2m$, the expected count for this
restriction is bounded by
\begin{equation}\label{integral}
 4m^2\int_{\Torus^3}
 \frac{|f|^W}{|1-qf|\,|1-qg|}\,d\nu .
\end{equation}

\paragraph{Axial frequencies.}
For either law, denoted by $f$, let $u$ be its axial frequency and
$\phi(u)=\E e^{\ii u X_{\rm ax}}$. Reflect both transverse components
of $X$ to obtain $Z'$ from $Z=e^{\ii\xi\cdot X}$. The phases agree in
law and $ZZ'=e^{2\ii uX_{\rm ax}}$. Expanding $(1-Z)(1-Z')$ and using
Cauchy--Schwarz gives
\[
 |1-\phi(2u)|\le2|1-f|+\E|1-Z|^2
 =2|1-f|+2(1-\operatorname{Re}f)\le4|1-f|.
\]
As $1-q\le|1-qf|$ and $q|1-f|\le2|1-qf|$, we have
\begin{equation}\label{axis}
 |1-q\phi(2u)|\le9|1-qf|.
\end{equation}

Put $H=(1-q\phi(2u))^{-1}$ and $p=1-1/\log N\in(0,1)$.
The principal power $H^p$ integrates to one. Its binomial series
converges absolutely uniformly since $|q\phi|\le q<1$, and every
positive power of $\phi(2u)$ integrates to zero since twice a sum of
independent axial displacements is a nonzero integer.
As $|H|\le N$ and $|\arg H|<\pi/2$ by positive real part,
\[
 \int_{\Torus}|H|\,d\nu\le N^{1-p}\int_{\Torus}|H|^p\,d\nu
 \le\frac{e}{\cos(p\pi/2)}
 \int_{\Torus}\operatorname{Re}(H^p)\,d\nu=O(\log N).
\]
Here $\cos(p\pi/2)=\sin(\pi/(2\log N))\ge1/\log N$ by concavity.

\paragraph{Transverse frequencies.}
For any transverse coordinate $v$, the single positive axial step
and that step followed by a $+v$ step are atoms, since the second step
keeps the height. Each has starred probability at least $1/36$ for
$N\ge2$. Their displacements differ by a unit $v$-step up to sign
in either reading. With an independent copy $X'$,
\[
 1-|f|^2=\E[1-\cos(\xi\cdot(X-X'))]
 \ge2(1-\cos\xi_v)/36^2 .
\]
Thus $1-\cos s\ge2s^2/\pi^2$ on the circle yields, for some $a_2>0$,
\begin{equation}\label{trans}
 |f(\xi)|\le e^{-a_2\xi_v^2}.
\end{equation}
Apply \eqref{axis} to the two denominators in \eqref{integral} on
distinct axes $x,y$ and \eqref{trans} to the numerator with $v=z$.
The bound factors into two axial integrals and a Gaussian integral
of order $W^{-1/2}$. Each restriction therefore costs
$O(m^2(\log N)^2W^{-1/2})=O(N^{-\kappa}(\log N)^2)$, as required.
\end{proof}

\section{Turns and successful joins}
\begin{lemma}\label{turn}
There are turn families of mass at least $a_1P^{-4}$ each, length
at most $P$ and rise $\Delta_y\ge50t$. Every $U$ has a strict initial
$y$-minimum and strict final $x$-maximum. Every $V$ has a strict initial
$x$-minimum and strict final $y$-maximum.
\end{lemma}
\begin{proof}
Call a walk mixed if it satisfies the weak versions of the two extrema
for $U$. Let $K(s)$ be mixed mass through length $s$, including the
empty walk. We first bound the mass $\mathcal P(s)$ of simple cycles
of perimeter at most $4s+4$, counted as unoriented edge sets modulo
translation and weighted by $\mu^{-\text{perimeter}}$.
Take both arcs from the least to the greatest vertex in lexicographic
$(x,y,z)$ order, ordering arcs by first step. Prepend and append a
$+x$ step to each, extending outside the cycle's $x$-range. These are
$x$-bridges even at constant $x$. Removing padding and aligning starts
recovers the cycle, so \eqref{renew} gives
\[
 \mathcal P(s)\le\mu^4\left(\sum_{j=1}^{4s+6}u_j\right)^2
 \le\mu^4(4s+6)^2 .
\]

Fix a displacement $(u,w_0,v)$ in $(x,y,z)$ order contributing mass
$K_0$ to $K(s)$. Translate each such walk to run from $S=(-u,0,0)$
to $(0,w_0,v)$, thus staying in $x\le0,y\ge0$. For reflections
$R_x,R_y$ in $x=1/2,y=-1/2$, apply respectively $1,R_x,R_xR_y,R_y$
to four ordered choices. They occupy disjoint regions. Join ends of
1 and 2, starts of 2 and 3, ends of 3 and 4, starts of 4 and 1, each
by a single edge as the endpoint coordinates permit. This is a simple cycle through
$S$, a unit square for zero displacement when all paths are empty.
Deleting the edges crossing either plane recovers all four paths by
region and prescribed start, retaining isolated vertices. Each cycle
class has at most $4s+4$ placements through $S$ by choice of vertex.
Accounting for the joining edges gives
\[
 K_0^4\le\mu^4(4s+4)\mathcal P(s)\le\mu^8(4s+4)(4s+6)^2 .
\]
Summing fourth roots over at most $(2s+1)^3$ displacements yields
$K(s)=O((s+1)^{15/4})$, hence $K(s)\le C_1(s+1)^4$.

Join $100t$ starred $y$-atoms. With probability at least $3/4$ their
length is at most $P-2$ by Markov's inequality. By uniqueness these
bridges have mass at least $(3/4)\rho^{100t}\ge1/2$ eventually and
height at least $100t$. Split at the first maximum of $x$. The prefix
is mixed. Reverse the suffix and negate its $y$-increments. It too
is mixed since the original end maximizes $y$ and the split maximizes
$x$. These operations are reversible, weights multiply and the two
rises sum to the height. At least one piece contributes to the mass
$K_*$ of mixed walks through length $P-2$ with rise at least $50t$.
Hence
\[
 1/2\le2K_*K(P-2),\qquad K_*\ge1/(4C_1P^4).
\]
Prepend $+y$ and append $+x$ to each qualifying walk. The new endpoints
are strictly below and strictly to the right of the old walk respectively,
and distinct. This injective padding gives $U$ mass $\mu^{-2}K_*$.
For $V$ take $V_i=U_{|U|}-U_{|U|-i}$. This involution preserves
displacement, injectivity and mass and exchanges the strict extrema.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{join}]
Use the families of Lemma~\ref{turn}. Given $b$, the rise of $B$ is
symmetric by reflection. For $f$ the displacement characteristic
function of a starred $x$-atom and $e_y$ the vertical unit vector,
Fourier inversion and \eqref{trans} give uniformly in $k\in\Z$
\[
 \Pi(\Delta_y B=k\mid b)
 =\int_{\Torus}e^{-\ii ku}f(ue_y)^b\,d\nu(u)
 \le\int_{\Torus}e^{-a_2bu^2}\,d\nu(u)=O(n^{-1/2}).
\]
Thus $\Pi(|\Delta_y B|<2P)=O(P/\sqrt n)=o(1)$ and
$\Pi(E)=1/2+o(1)$.

By Markov's inequality the two length failures in \eqref{good} cost
at most
\[
 \frac{(4h+2n)m+2P}{D}+\frac{2nm+2P}{h}=O(N^{-\kappa}).
\]
Fix counts and turns. Translate the end of $A$ to zero and read $A$
backward and $B$ forward from origins separated by the displacement
of $U$. For $B,C$ translate the end of $B$ to zero and read $B$
backward and $C$ forward with separation given by $V$. Each pair
remains independent with fixed origins at distance at least $50t$
and counts at most $N$ eventually. Lemma~\ref{perp} bounds both failures
before imposing $E$. A union bound gives $\Pi(E\setminus G)=o(1)$.

On $G$, consecutive pieces meet only at their junction by a final
maximum followed by a strict initial minimum along $y,x,x,y$,
respectively. The positive $x$-span of $B$ separates $U,V$.
Relative to the end of $A$, all of $A,U$ lie at heights at most $P$.
But $V$ starts at height at least $50t+2P$ and has length at most $P$,
so all of $V,C$ lie above $P$. This separates $A$ from $V,C$ and
$U$ from $C$. Condition \eqref{good} covers the other pairs.

Each outer rise is at least $h$ by atom count. Every vertex of the
middle three pieces lies fewer than $h$ steps from both the end of $A$
and the start of $C$. Its height is therefore strictly above the initial
height of $A$ and strictly below the final height of $C$. Since $C$
starts above the end of $A$, the outer bridge inequalities complete
the proof.
\end{proof}

\section{The weighted count}\label{count}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $w_\tau$ be the product of the five weights. By unique decomposition
each arm determines its atom count. Since starred probabilities are
$w/\rho$ on their support, Proposition~\ref{join} gives
\begin{align*}
 \frac{w_\tau}{\Pi(\tau)}
 &=(h+1)^2(n+1)\rho^{a+b+d}Z_UZ_V\\
 &\ge a_3 h^2 nP^{-8}\ge a_4N^{3/2-76\kappa},
\end{align*}
using $a+b+d\le4h+2n$ and $P\le N^{10\kappa}$. By Jensen's inequality and
\eqref{gain},
\begin{align*}
 \mathcal S&:=\E_\sigma\sum_{\tau\in G}w_\tau Q_\omega(T)\\
 &\ge a_4N^{3/2-76\kappa}\Pi(G)
 \exp\big(\E_{\Pi,\sigma}[\log Q_\omega(T)\mid G]\big)\\
 &\ge a_5N^{3/2-76\kappa+1/4000}.
\end{align*}

Fix the shift and an output bridge. Given $|U|,|V|,|C|$ and $T$,
subtraction determines $|B|$ and cutting recovers the tuple.
For each of at most $P^2(D+1)$ choices of the first three lengths
we can thus sum over $T$ by \eqref{total}. On $G$, $w_\tau=w(\omega)$,
and total output bridge mass is at most $\sum_{j=1}^D u_j\le D$ by
\eqref{renew}. Consequently
\[
 \mathcal S\le P^2(D+1)(D+1+2N^{1/8})D=O(N^{3/2+32\kappa}).
\]
The exponent in the lower bound exceeds that in the upper bound by
$1/4000-108\kappa=71/500000>0$, a contradiction.
Thus eventually $M_N>N^\kappa$. For finitely many smaller $N$ use
$M_N\ge1$ and decrease $c$. Lemmas~\ref{normal} and~\ref{cap} give
the remaining assertions.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@article{DCH,
  author  = {Duminil-Copin, Hugo and Hammond, Alan},
  title   = {Self-avoiding walk is sub-ballistic},
  journal = {Communications in Mathematical Physics},
  volume  = {324},
  number  = {2},
  pages   = {401--423},
  year    = {2013},
  doi     = {10.1007/s00220-013-1811-1},
  note    = {\url{https://doi.org/10.1007/s00220-013-1811-1}}
}

@misc{APPP,
  author = {Arik{\"o}k, Ekin and Panagiotis, Christoforos and Pischke, Nicholas and Powell, Thomas},
  title  = {Quantitative sub-ballisticity of self-avoiding walk on {$\mathbb{Z}^d$}},
  year   = {2026},
  eprint = {2610.40520},
  archivePrefix = {arXiv},
  primaryClass = {math.PR},
  howpublished = {arXiv:2610.40520},
  doi    = {10.48550/arXiv.2610.40520},
  note   = {\url{https://doi.org/10.48550/arXiv.2610.40520}}
}

@misc{Shmalo,
  author = {Shmalo, Yitzchak},
  title  = {Partial results on quantitative sub-ballisticity of self-avoiding walk on {$\mathbb{Z}^d$}: A logarithmic power saving},
  howpublished = {Zenodo},
  year   = {2026},
  doi    = {10.5281/zenodo.25493146},
  note   = {\url{https://doi.org/10.5281/zenodo.25493146}}
}

@article{KP,
  author  = {Krachun, Dmitrii and Panagiotis, Christoforos},
  title   = {Quantitative sub-ballisticity of self-avoiding walk on the hexagonal lattice},
  journal = {The Annals of Probability},
  volume  = {54},
  number  = {3},
  pages   = {1109--1125},
  year    = {2026},
  doi     = {10.1214/24-AOP1730},
  note    = {\url{https://doi.org/10.1214/24-AOP1730}}
}
\end{document}